\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[letterpaper,left=1.03in,right=1.03in,top=1.01in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdftitle={Finite Cores Suffice Through Twelve Vertices: Attainment in Problem 5.2 of Kuang, Sun, Wang, and Zeng}}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{10}{10}{8}{8}
\newcommand{\hd}[1]{\par\addvspace{14pt plus 4pt minus 2pt}\noindent{\large\bfseries #1}\par\nobreak\vspace{3pt}\nobreak}
\newcommand{\subh}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\fmark}{\hfill\(\square\)}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\link}[2]{\href{#1}{\textit{#2}}}
\newcommand{\refdoc}[2]{\href{https://doi.org/#1}{\textit{#2}}}

\newcommand{\fn}[1]{\operatorname{#1}}

\newcommand{\cP}{\mathbb P}

\newcommand{\al}{\alpha^{*}}

\newcommand{\Ssum}{\sum_{i\ge k}}

\begin{document}
\thispagestyle{empty}

\newcommand{\papertitle}{\normalfont\bfseries\fontsize{18}{22}\selectfont}
{\papertitle\baselineskip=22pt Finite Cores Suffice Through Twelve Vertices\par}
\vspace{10pt}
{\large Attainment in Problem 5.2 of Kuang, Sun, Wang, and Zeng\par}
\vspace{12pt}

{\scshape Kevin Cui\par}\vspace{9pt}
\textbf{Abstract.}
Can maximizing copies of a fixed finite graph $H$ under an edge budget
ever force an asymptotically extremal host to use infinitely many
weighted core vertices? Addressing Problem 5.2 of Kuang, Sun, Wang, and
Zeng, we prove that a finite complete core attains the variational
supremum for every nonempty simple graph $H$ without isolated vertices
satisfying $2\alpha^*(H) - |V(H)| \le 2$ or $|V(H)| \le 12$, where
$\alpha^*(H)$ is the fractional independence number, as well as whenever
no admissible core leaves two independent edges ($2K_2$) as its balanced
remainder or some such core has at most two vertices. Any counterexample
is therefore forced to have at least $13$ vertices, deficiency
$2\alpha^*(H) - |V(H)| \ge 3$, and an admissible $2K_2$ remainder with
at least three core vertices. Our proof reduces the subset-weight
optimization to a decreasing $\ell^1$ sequence with a residual clique
budget that absorbs mass lost in weak limits, then rules out essential
infinite tails through first and second variations across equal-weight
groups, a record-cut tail inequality, a quantitative bound on
repeated-sample pattern probabilities for single-centre remainders, and
third-order nilpotent-algebra expansions paired with inverse-function
moment truncation. The proofs through twelve vertices use no graph
enumeration; the finite rational inequalities of the pattern-probability
bound are kernel-certified in Lean 4, while standalone Python scripts
independently check intermediate identities and all isomorphism classes
without isolated vertices up to eight vertices.

\subh{Scope}
The main assertion is an existence result. It gives neither a
universal bound on the required core order nor a proof for every
finite graph. The general question remains open in this work.
All results here concern the graph variational formula, with its
residual clique budget. They do not assert attainment by an ordinary
finite hypergraph template in the more general formulation.

\subh{Verification}
The proof through twelve vertices uses no graph enumeration.
The script \code{anc/finite\_core.py} separately examines all
isomorphism classes without isolated vertices up to eight vertices,
and \code{anc/core\_check.py} checks intermediate two-centre identities.
Finite rational inequalities in the proof for an arbitrary single centre
are checked in Python and kernel-certified in Lean~4
(\code{anc/Profile.lean}). The analytic arguments are mathematical proofs.

\hd{1. The optimization problem}

Does the extremal subgraph-count constant of a finite graph ever require
an unbounded sequence of core vertices in the limit? For an \(m\)-edge
host graph and a fixed nonempty simple graph \(H\) without isolated
vertices, the maximum number of copies of \(H\) has order
\(\Theta(m^{\al(H)})\) by Alon \cite{A1,A2} and
Friedgut--Kahn \cite{FK}, and Kuang, Sun, Wang and Zeng \cite{K}
determined the exact leading constant as a supremum over weighted finite
complete cores, asking in Problem~5.2 whether a single finite core
always attains it. In this paper we prove finite attainment whenever
\(2\al(H)-|V(H)|\le 2\) or \(|V(H)|\le 12\), and more generally whenever
every admissible remainder avoids two independent edges or some core
leaving two independent edges has at most two vertices (Theorem~A).

To state the problem precisely, fix a nonempty finite simple graph \(H\)
with no isolated vertices. Write \(h=|V(H)|\), let \(a=\al(H)\) be the
maximum of \(\sum x_u\) subject to \(0\le x_u\le1\) and \(x_u+x_v\le1\)
on edges, and put \(d=2a-h\). This is a nonnegative integer by
half-integrality \cite{NT} (see also \cite[Lemma 4.2]{K}). A graph is
balanced if its fractional independence number is half its order. Allow
the empty graph.

For \(S\subseteq V(H)\), let \(Z_S\) be the isolated vertices of
\(H-S\), and \(B_S\) the remaining induced graph. Call \(S\)
admissible when \(B_S\) is balanced and \(|Z_S|+|B_S|/2=a\).
Here \(|B|\) denotes order. Write \(Z,B\) if \(S\) is understood.
An admissible set is full when \(B\) is empty. Every \(z\in Z\)
has a nonempty neighbourhood contained in \(S\).

\subh{Reduction}
By \cite[Corollary 1.3 and Proposition 4.7]{K} take a complete
core. Each nonempty subset \(A\) of it has weight \(y_A\ge0\)
at cost \(|A|y_A\). The budget is one. Order the marginal weights
\(p_i=\sum_{A\ni i}y_A\) decreasingly, allowing ties. For any
nonempty \(\Gamma\),
\[
      Y_\Gamma=\sum_{A\supseteq\Gamma}y_A\le\min_{i\in\Gamma}p_i .
\]
Putting \(y_{\{1,\ldots,j\}}=p_j-p_{j+1}\), with a terminal zero,
achieves all bounds at once with unchanged cost. The objective
increases weakly with each \(Y_\Gamma\) at fixed cost. We thus seek
the supremum of
\[
 \boxed{\ F(p,c)=\sum_{S\ {\rm admissible}}(2c)^{|B|/2}
          \sum_{f\in\fn{Inj}(S,\mathbb N)}
            \prod_{z\in Z}\min_{u\in N_H(z)}p_{f(u)},\quad
              c=1-\sum_i p_i\ge0.\ }                       \tag{1}
\]
Initially \(p\) has finite support. An empty product and \(0^0\)
equal one. Here \(f\) ranges over injections. The question asks for attainment with finite support.

\subh{Theorem A}
Finite attainment holds if \(d\le2\), or if no admissible \(S\)
leaves \(B_S=2K_2\), or if some such \(S\) has at most two vertices.
In particular it holds for \(h\le12\). We also prove further
sufficient conditions, including a centre with two or more leaves
and an arbitrary balanced remainder.

\hd{2. Compactness with a residual clique}

For an admissible \(S\), write \(N_Z(U)\) for its neighbours in \(Z\)
from a set \(U\subseteq S\). We always have
\[
                         |N_Z(U)|\ge |U|.                   \tag{2}
\]
Otherwise, in the optimal vector \(0_S,1_Z,(1/2)_B\), change \(U\)
and \(N_Z(U)\) to \(1/2\). This would increase the objective.
Hall's theorem now matches each vertex of \(S\) to a different
neighbour in \(Z\). Thus the product in (1) is at most
\(\prod_{u\in S}p_{f(u)}\). The formula extends to summable
sequences. The part of any inner sum using a label beyond \(K\)
is at most \(h\sum_{i>K}p_i\). It follows by truncation that the
extension is continuous for convergence in \(\ell^1\).

\subh{Lemma 1}
The supremum is achieved by some summable sequence.

\emph{Proof.}
Pass to a coordinatewise convergent subsequence of finite near
maximizers \(p^{(j)}\), with limit \(p\) of sum at most one.
Fix \(K\). In a summand for \(S\) let \(R\) map into the first \(K\)
labels and \(T=S\setminus R\) into the rest.
If \(|N_Z(T)|>|T|\), one neighbour in \(N_Z(T)\) is not matched
to \(T\). Its factor is at most \(p^{(j)}_{K+1}\).
If matched to a head vertex, discard the bound on that one vertex
and count at most \(K\) possible labels for it. All others are
paid for by the matching. The total of these terms is
\(O_H(Kp^{(j)}_{K+1})\).

Otherwise \(W=N_Z(T)\) and \(T\) have a perfect matching.
Now \(R\) is admissible. Its isolates are \(Z\setminus W\), and
its remainder \(J\) on \(B\cup T\cup W\) is balanced because a
fractional perfect matching on \(B\) combines with the matching
between \(T\) and \(W\) (equivalently, any fractional independent
set on \(J\) of weight above \(|J|/2\) would extend to \(H\) by
\(0_R\) and \(1_{Z\setminus W}\), contradicting \(a=\al(H)\)). Fix the injection of \(R\).
Every factor for \(W\) is determined by neighbours in \(T\)
because their labels have weakly smaller mass. These extensions
are among the summands of (1) applied to \(J\) on the tail.
For fixed \(R\) and its injection we sum over all admissible
\(T\) together. The remainder and its injection recover this
choice since \(S=R\cup T\). Thus the bound is counted only once.
With tail budget \(b=1-\sum_{i\le K}p_i^{(j)}\), their total is
at most \((2b)^{|J|/2}\) by \cite{A1} and \cite[Theorem 1.2 and Corollary 1.3]{K}
and homogeneity. This includes \(b=0\).

Transfer the entire tail to the clique and take the upper limit.
The possible loss is \(O_H(Kp_{K+1})\), tending to zero as
\(K\to\infty\) by decreasing summability. Use \(\ell^1\) continuity
on the limit's truncations. The reverse bound also follows by
truncating. \fmark

\hd{3. A first variation at infinity}

Write \(V>0\) for the maximum. If \(H\) is balanced an empty core
achieves \(2^{h/2}\), the known upper bound \cite{A1}.
Suppose henceforth an optimizer has infinitely many positive
coordinates. Group equal positive weights in decreasing order.
Each group is finite. Vary its total mass at fixed multiplicity,
sharing changes equally. On any fixed finite set of groups this
gives a polynomial in the varying masses while strict gaps between
groups persist. Its coefficients are finite by nonnegativity and
the bound from (2).

At a maximum, all derivatives with respect to group totals are
equal by mass transfers between two groups. If \(c>0\) they equal
the derivative in \(c\) as well. Homogeneity, summing nonnegative
contributions, makes the common value \(aV\).
A vertex \(x\in S\) will be called a leaf on the core side
if it has just one neighbour \(z\) in \(Z\).
Define \(L\) by summing (1) over such marked \(x\), dropping
its label and the factor for \(z\), and retaining the clique factor.

\subh{Lemma 2}
We have \(L=aV\). If \(c=0\), some full set has a leaf on the core
side. If \(c>0\), every admissible remainder is a matching.

\emph{Proof.}
Take the derivative of a group total as the group recedes to infinity.
Assign each minimum to one attaining vertex, breaking ties
arbitrarily within a group. Fix the other labels and one vertex
mapped to this group. Eventually it takes all factors incident to
it, so only a vertex of degree one into \(Z\) contributes in the
limit. Differentiating selects an attaining factor \(z^*\) and an incident
vertex \(x^*\) in the group. In a fixed Hall matching from (2), if
\(z^*\) is matched to another vertex \(v^*\), then the matched factor
of \(x^*\) is at most the group weight, which is at most the mass at
\(v^*\) since \(z^*\) attains its minimum at \(x^*\). Summing over
the group labels cancels the group multiplicity, so the contribution
is bounded by \(h\) times the product of the other masses.
Dominated convergence gives \(L=aV\).

Removing a leaf \(x\) on the core side leaves an admissible set
\(S\setminus\{x\}\) with new remainder \(J\) on \(B\cup\{x,z\}\).
There \(z\) is a leaf with neighbour \(x\).
Conversely remove any leaf \(z\) and its neighbour \(x\) in a
balanced remainder. The rest is balanced because an optimal
fractional independent vector on the rest extends by \(x=0,z=1\).
This also excludes newly isolated vertices. Thus \(L\) is the
derivative in \(c\) with \(|J|\) replaced by the number of leaves
of \(J\). At positive \(c\) every inner sum is positive, so equality
requires every nonempty remainder to consist of independent edges.
The zero-budget assertion follows from \(L>0\). \fmark

In particular an admissible single-edge remainder is necessary
for an infinite optimizer. When \(c>0\), remove edges of any
nonempty matching remainder one at a time to see this.

\hd{4. A tight pair with a common neighbour}

\subh{Lemma 3}
Suppose a full set has two vertices \(x,y\) whose neighbourhoods in
\(Z\) intersect and have union of size two. No infinite optimizer
exists. For an optimizer with \(c>0\), any admissible set with
this property suffices.

\emph{Proof.}
At a putative infinite optimizer let group \(i\) have multiplicity
\(m_i\) and total mass \(t_i\). Let \(F_{ij}\) denote second derivatives
in those totals, holding the remainder fixed. Two-way perturbation
of any two distinct groups gives
\[
                    F_{ii}+F_{jj}\le2F_{ij}.                 \tag{3}
\]

For \(i<j\) both tending to infinity, \(F_{ij}\) tends to a common
number \(D\). In each admissible set take an ordered pair \(u,v\)
with exactly two neighbours in total in \(Z\) and with \(v\)
having just one. Drop these two labels and the two neighbour
factors and sum the remaining terms, with their clique factors.
This defines \(D\).

Indeed, assign each minimum to an attaining vertex as before.
Fix the remaining labels. Once both groups are later than all
fixed labels, every factor touching the pair comes from these two
groups. More than two factors leaves a vanishing factor after
differentiation. With exactly two factors the later group takes
all those incident to \(v\), so exactly its degree-one case
survives. A mixed derivative selects two distinct attaining factors from
groups \(i\) and \(j\) and contributes at most \(h^2/(t_i t_j)\)
times the original summand. By the same Hall-matching replacement as
in Lemma 2 (chaining the minimum inequalities if either differentiated
factor is matched to another vertex), dropping those two factors
leaves at most the product of the remaining masses, and the choice
counts cancel the multiplicities \(m_i m_j\). This gives a summable
bound on the remaining labels.

Define \(E\) as for \(D\) without the degree-one condition on \(v\).
On the diagonal count only assignments with two vertices in
group \(i\) and all others strictly earlier. Both factors are
group masses divided by \(m_i\). Their second derivative gives
\(2/m_i^2\), cancelled in part by counting ordered pairs twice.
Consequently \(F_{ii}\ge(1-1/m_i)(E-o(1))\).
The shared pair gives \(E>D\), by placing a degree-two vertex
second. Unbounded multiplicities contradict (3) along a subsequence.

For bounded multiplicities send a degree-two vertex of the pair
to group \(i\), the other to any earlier unoccupied label, and fix
all other labels near the start. Then \(F_{ii}\) is at least a
positive constant times \((\sum_{j<i}m_j-h)/m_i\), again violating
(3). \fmark

\hd{5. When two independent edges cannot remain}

A connected noncomplete four-vertex balanced remainder allows
Lemma 3. It has a degree-two vertex, since otherwise the only
connected noncomplete case is a three-leaf star. Leave that vertex
and its nonneighbour as isolates and add the other two to the core.
The latter share the chosen degree-two neighbour and have just
two neighbours among the isolates. Neither was adjacent to the
old isolates. This is a full extension.

\subh{Lemma 4. A tail inequality}
Let \(w_j\ge0,\ S_k=\Ssum w_i>0\) and let \(U_k\) be positive,
nonincreasing and tending to zero. If \(S_k/U_k^\nu\to0\)
for some \(\nu>0\), there are arbitrarily late cuts \(k\) with
\[
            \Ssum w_i U_i\ge\frac{\nu}{1+\nu} U_k S_k .
\]
Indeed take a record maximum of \(S_k/U_k^\nu\) on any sufficiently
late tail. For \(J\) sampled with masses \(w_j/S_k\) on \(j\ge k\),
the first \(j\) with \(U_j\le x\) gives
\(\cP(U_J\le x)\le(x/U_k)^\nu\) for \(0<x<U_k\).
Integrate the complementary probability. When \(U_j\) is constant
on each group, the cut can start a group. \fmark

\subh{Theorem 5}
If no admissible remainder equals \(2K_2\), finite attainment holds.

\emph{Proof.}
Assume an infinite optimizer, nonbalanced \(H\), and no obstruction
of Lemma 3. If a full set has a leaf \(x\) on the core side with
neighbour \(z\), removing it leaves an admissible set \(R\) with
remainder \(xz\). Every vertex of \(R\) has at least two neighbours
in \(Z_R\). Otherwise removing one more core leaf would leave
a four-vertex graph containing two independent edges. With an
extra edge this graph is connected and noncomplete because the
new leaf misses the first edge. Both possibilities are excluded.

Thus a full set has at most one such leaf.
Each admissible single-edge remainder has two full extensions.
Fix an injection \(f\) of its core \(R\) and one extension direction.
Write \(w_f\) for its product over the old isolates. Put
\[
  L_f=\sum_{i\notin {\rm im}(f)}\min(p_i,b_f),
\]
where \(b_f\) is the smallest mass on old neighbours of the new
isolate \(z\), or infinity if there are none.

\hd{6. Charging a tail twice}

The objective equals the sum of all \(w_f(L_f+c)\), one per
direction and injection, plus the full terms with no core leaf.
For positive \(c\) this follows from Lemma 2 and the exclusion of
two independent edges as a remainder, which also excludes larger
matching remainders. Each direction receives half the edge's
clique contribution.

Group these \(w_f\) by the largest label \(j\) of \(f\), with total
\(w_j\). Here \(R\ne\varnothing\) by nonbalance. Put
\[
 T_j=\sum_{i\ge j} p_i,\qquad
 U_j=\sum_i\min(p_i,p_j)-hp_j=T_j+(j-1-h)p_j.
\]
Eventually \(U_j\ge T_j>0\), \(U_j\) decreases weakly to zero,
and \(L_f\ge U_j\).
Since the vertex at label \(j\) has at least two incident factors,
\(w_j=O_H(jp_j^2)\). Keep the factor matched to it by (2) and
one other incident factor. This loses the matching bound at no
more than one other vertex, with at most \(j\) label choices.
Consequently
\[
              S_k=\Ssum w_i=O_H(U_k T_k)=O_H(U_k^2)
\]
by \(jp_j\le U_j+hp_j\). Lemma 2 gives
\(\sum_j w_j=aV>0\). Infinitely many positive labels give \(S_k>0\).

At a group boundary \(k\), multiply all masses from \(k\) on by
a variable \(t\), holding the other coordinates and \(c\) fixed.
Differentiate at one. Section 3 gives \(aV T_k=T_k\sum_j w_j\).
If every label of \(f\) is earlier, \(L_f\) contributes derivative
\(T_k\). Otherwise \(w_f\) has at least two tail factors,
and the derivative of \(L_f\) is nonnegative. Ignoring other
nonnegative contributions and cancelling the head terms gives
\[
                       2\Ssum w_i U_i\le T_k S_k.
\]
Lemma 4 at \(\nu=3/2\) gives a lower bound of
\(6U_k S_k/5\) on the left, a contradiction. \fmark

\subh{A consequence}
A counterexample would require a full set, an admissible
single-edge remainder, an admissible remainder of exactly two
independent edges, and no connected noncomplete four-vertex
remainder. These constraints concern the fixed graph alone.

\hd{7. Assigning one or two factors per vertex}

\subh{Theorem 6}
Suppose that in every full set \(S\), the isolates can be assigned
to their neighbours so that each vertex of \(S\) receives one
or two isolates. Then finite attainment holds. This includes
every graph with \(d=1\).

\emph{Proof.}
Suppose the maximum cannot be attained finitely. We may bound
it using full sets alone. At zero \(c\) this follows by truncation
and normalization. At positive \(c\), all remainders are matchings
by Lemma 2. Keep the first \(J\) weights and put the remaining
budget \(b=1-\sum_{i\le J}p_i\) on \(N\) new equal labels.
Take \(N\) so large that their weight \(b/N\) is at most \(p_J\).

For an admissible set \(R\) injected into the first \(J\) labels,
orient each of the \(r\) edges of its remainder by assigning one
endpoint to a new, distinct core label and the other to the
isolates. This gives a full set. Each new isolate contributes
\(b/N\). Old factors are unchanged. Restricting a resulting injection
to the original labels recovers \(R\) and its injection, so there
is no overcount. The total new factor satisfies
\(2^r(N)_r(b/N)^r\to(2b)^r\).
Take \(N\to\infty\) and then \(J\to\infty\).
Hence the supremum using finite sequences with \(c=0\) equals \(V\).

For a full set write \(s=|S|=h-a\). We have \(|Z|=s+d\).
Bound each minimum by its assigned factor. The upper bound,
the same for every full set, is
\[
          \sum_{i_1,\ldots,i_s\ {\rm distinct}}
                p_{i_1}^2\cdots p_{i_d}^2 p_{i_{d+1}}\cdots p_{i_s}.
\]
At equal positive weights all these bounds are exact.

On a finite simplex take a maximizer with fewest positive entries.
Fix the sum \(u\) of two entries, and vary their product \(v\).
The polynomial in \(v\) is convex. The only nonconstant symmetric
pieces are \(u^2-2v,v,uv,v^2\), with nonnegative coefficients.
Unequal positive entries would allow an endpoint maximum at
\(v=0\), a contradiction. With \(q\) equal atoms the value is
\((q)_s/q^{s+d}\), tending to zero for \(d>0\). Thus a finite \(q\)
achieves the supremum, a contradiction. If no full set exists,
the full-set supremum was zero. For \(d=1\) use (2) and assign
the one extra isolate arbitrarily to a neighbour. \fmark

\hd{8. One repeated sample and distinct singletons}

For integers \(D,r\ge1\), let \(W_{D,r}(p)\) be the probability
in independent draws that \(D\) designated draws agree, while
the other \(r\) draws are all different from each other and from
the repeated value. This is a specified pattern probability in
the sense of \cite{O}. Put
\[
     A(D,r)=\max_{0\le x\le1}x^D(1-x)^r
                  =D^D r^r/(D+r)^{D+r}.
\]
We use this notation also for nonnegative real parameters, with
\(A(0,0)=1\).

\subh{Lemma 7}
For all \(D,r\ge3\), we have \(W_{D,r}(p)<(8/5) A(D,r)\).

First take \(D=3\). Observe two designated draws and
\(k=\lfloor(2r+1)/3\rfloor\) singletons. By the averaging argument
of Theorem 6 their success probability is at most
\[
       P_k=\max_{q\ge k+1}\frac1q\prod_{i=1}^k(1-i/q)
       \le \min\left(\frac{2k^k}{(k+1)^{k+2}},\frac2{e k(k+1)}\right).
\]
Use arithmetic versus geometric means for the first estimate,
and \(1-u\le e^{-u}\) for the second. Countable distributions
follow by truncation. For \(b=r-k\), the conditional probability
for the remaining draws is at most \(A(1,b)\), by retaining only
the requirement to repeat the given value once and avoid it
\(b\) times. Multiply the bounds.

For \(3\le r\le9\), the first estimate gives the following strict
upper bounds relative to \(A(3,r)\) as \(r\) increases,
\[
        1.581,\ 1.571,\ 1.554,\ 1.493,\ 1.488,\ 1.484,\ 1.456 .
\]
For larger \(r\) use
\(I(x,y)=\exp((y-x)^{-1}\int_x^y\log t\,dt)\).
By concavity \(\sqrt{xy}\le I(x,y)\le(x+y)/2\).
Substitute \(A(3,r)=(3/(eI(r,r+3)))^3\) and
\(A(1,b)=1/(eI(b,b+1))\). The second bound gives
\[
              \frac{W_{3,r}}{A(3,r)}\le
                  \frac{2e(r+3/2)^3}{27k(k+1)\sqrt{b(b+1)}}.
\]
In each residue class modulo three, extend \(k,b\) with slopes
\(2/3,1/3\). The log derivative of the denominator exceeds
\(4/(3(k+1/2))+1/(3(b+1/2))\ge3/(r+1)\).
Thus the ratio bound decreases. At \(r=10,11,12\), square and
use \(e<11/4\) to get the strict bound \(8/5\).

\hd{9. A uniform bound for the remaining multiplicities}

For \(D\ge4,\ t=r/D\ge18\) first use two designated draws
and \(k=\lfloor2t\rfloor\) singletons. Since \(r-k\ge(D-2)t\),
\[
 \frac{W_{D,r}}{A(D,r)}
 \le \frac{2}{e k(k+1)}\frac{A(D-2,r-k)}{A(D,r)}
 \le\frac{2e(1+t)^2}{(2t-1)2t}<\frac85 .
\]
Use \((1+1/t)^t\le e\). The last bound decreases for \(t\ge18\).

For \(t<18\) write \(U(j)\) for an upper bound on \(W_{3,j}\).
Take \(U(1)=4/27\) from \(\max x^2(1-x)\).
For \(U(2)=5/108\), let \(q\) be a largest mass and \(Z\)
the sum of squares of the others. We have
\[
 W_{3,2}\le q^3((1-q)^2-Z)+(4/27)Z.
\]
If \(q^3\ge4/27\) use \(A(3,2)\). Otherwise \(Z\le q(1-q)\)
gives \(q(1-q)(4/27+q^2(1-2q))\le\frac{1}{4}(\frac{4}{27}+\frac{1}{27})=5/108\),
since \(q(1-q)\le 1/4\) and \(q^2(1-2q)\le 1/27\) on \([0,1]\).
For \(j\ge3\) use the first estimate of Section 8 with \(r=j\),
but use \(P_2=12/125\) and \(P_3=210/4096\) when appropriate.
The continuous maximizing \(q\) solves
\(\sum_{i=1}^k i/(q-i)=1\), hence lies between
\(k(k+1)/2\) and \(k(k+1)/2+k\). Compare adjacent integers.

By observing either one designated draw or three and \(j\)
singletons, we may take the minimum of
\[
     \frac{A(D-1,r)}{A(D,r)},\qquad
     U(j)\frac{A(D-3,r-j)}{A(D,r)}\quad(1\le j\le r).
\]
For a fixed split \((a,j)\) the log derivative in \(r\) has sign
\(ar-Dj\), so a closed interval needs only its two endpoints.
At fixed \(t\) the ratio cannot increase with \(D\), since
\(A(u+v,w+z)\le A(u,w)A(v,z)\) and \(A(D,Dt)=A(1,t)^D\).

Check integer \(r\) for \(D=4,5\) and adjacent unit intervals in
\([0,108]\) for \(D=6\). The same split must work at both ends.
Take \(j\) nearest \(3r/D\) at the left end, rounding ties up,
except for \(D=6\) where \(j=0\) for \(r<3\) and \(j=2\) for \(r=5\).
Zero denotes the one-draw bound. Each of the 264 tests gives
a ratio below \(8/5\), certified by \code{Profile.whole}.
For \(D\ge6\) compare with \(D=6,r=6t\). This proves Lemma 7.
\fmark

\hd{10. A centre with a balanced remainder}

\subh{Theorem 8}
Suppose deleting a vertex \(o\) with \(D\ge3\) private leaves
and all those leaves results in a balanced graph \(J\). Then finite
attainment holds. For \(D=2\) this follows from Theorem 6.

\emph{Proof.}
Every optimum fractional independent vector takes \(o\) to zero
and its leaves to one. Indeed the star and \(J\) give separate
upper bounds that are simultaneously attainable.

If \(J\) is a matching, use Theorem 9 below. Otherwise an infinite
optimizer has \(c=0\) by Lemma 2. There is a full set, so \(J\)
has even order \(2r\). Its independent transversal of size \(r\)
and the complementary \(r\) vertices have a perfect matching by
(2) applied inside \(J\). If \(J\) has just one extra edge, use
the four-vertex path obstruction, moving the other matched pairs
into a full orientation first. For \(r\le2\) every remaining
nonmatching case is covered by Section 5, since a complete
four-vertex graph has no independent pair.

With at least two extra edges, choose one endpoint of each
matched pair for the independent set. Each extra edge forbids
a quarter of the \(2^r\) choices. Two distinct extra edges forbid
choices with intersection of size at most \(2^r/8\), as they
jointly specify at least three choices or are incompatible.
There are at most \(5\cdot2^r/8\) full sets.

The leaves of \(o\) contribute the \(D\)-th power of one mass.
On each matched pair use the mass of the core endpoint as an
upper bound. For \(r\ge3\), Lemma 7 now gives
\[
          F(p,0)\le (5/8)2^r W_{D,r}(p)<2^r A(D,r).
\]
But a single atom of mass \(D/(D+r)\) and the remaining clique
budget give at least the right side using the admissible set
\(\{o\}\). This contradicts maximality. \fmark

\subh{Consequence for deficiency two}
If Theorem 6 does not apply, some full set contains \(X\)
that is the entire neighbourhood constraint of more than \(2|X|\)
isolates, meaning their neighbourhoods lie inside \(X\). Indeed,
otherwise Hall with two slots per vertex assigns every isolate.
An empty vertex can then take a unit by an alternating path from
a doubly occupied vertex, since (2) rules out a blocked search.
Matching the other vertices needs another \(|S|-|X|\) isolates,
so \(2=d\ge|X|+1\). Hence \(X=\{o\}\) with exactly three leaves.
The remaining matching from (2) covers the rest, giving the
balanced remainder required in Theorem 8.

\hd{11. Several centres and an arbitrary matching}

Let \(A\) be a nonempty set of centres. Each has \(d_x\ge2\)
private leaves. Add \(r\) disjoint edges. Edges within \(A\)
and from \(A\) to endpoints of the matching are unrestricted.
There are no other edges.

\subh{Theorem 9}
Finite attainment holds if any of the following is true.
\begin{itemize}
 \item There is only one centre.
 \item All \(d_x\ge3\).
 \item Each centre with \(d_x=2\) touches the matching.
\end{itemize}

\emph{Proof.}
Assume \(r\ge2\) by Theorem 5. The stars and the matching give
a simultaneous upper bound on the fractional independence number.
All optima put the centres at zero and the leaves at one. Every
matching edge either stays in the clique part or contributes one
core label and one isolate.

Work in the commutative algebra with \(X_1^2=\cdots=X_r^2=0\).
Let \(Y=\sum X_a\) and let \([*]\) extract the coefficient of
\(X_1\cdots X_r\). For an injection \(f\) of \(A\), put
\[
 w_f=\prod_{x\in A}p_{f(x)}^{d_x},\qquad
 h_{aj}=\sum_{u\in a}\min(\{p_j\}\cup
                   \{p_{f(x)}:x\in A,\ xu\in E(H)\}),
\]
where \(a\) ranges over the matching edges and \(u\) over their
endpoints. Exactly,
\[
    F=[*]\sum_f w_f P_f,\qquad
    P_f=\exp(2cY)\prod_{j\notin{\rm im}(f)}
                      (1+\sum_a h_{aj} X_a).
\]
One label can be chosen at most once. The exponential supplies
unassigned edges. All coefficients are bounded in terms of \(H\),
since \(h_{aj}\le2p_j\). Log and exponential series terminate in
degree \(r\) on elements with the appropriate constant term.

At a putative infinite optimizer, take \(k\) at a group start,
put \(M_j=\Ssum p_i^j,\ T=M_1,\ L_i=\sum_j\min(p_i,p_j)\).
Multiply all masses from \(k\) onwards by \(t\), replacing
\(c\) by \(c+(1-t)T\). Primes denote derivatives at \(t=1\).
We have \(F'=0\) even when \(c=0\), since every remainder is a
matching and the derivative in \(c\) equals \(L=aV\) by Section 3.
At the boundary use the left derivative.

\hd{12. The derivative after subtracting collisions}

If \(f\) uses only labels before \(k\), every tail factor is
\(1+2tp_jY\). On taking the log derivative its linear term
cancels that of the clique. Hence
\[
             P'_f=P_f(-4M_2Y^2+O_H(M_3)).
\]
The head injections contribute \(-4K M_2+O_H(M_3)\), with
\(K=[*]Y^2\sum_f w_f P_f>0\). Extending the coefficient sum to all
injections costs \(O_H(M_2^2)\), and \(M_2^2\le T M_3\).
Two or more tail centres also contribute \(O_H(M_2^2)\) to the
derivative. One tail centre with \(d_x\ge3\) costs \(O_H(M_3)\).
These estimates follow termwise, since a moving minimum has
derivative bounded by itself and the clique derivative is bounded.

Suppose only \(x\), with \(d_x=2\), uses a tail label \(i\).
Fix the remaining head injection \(g\). Omit from \(h_{aj}\)
each direction with \(xu\in E(H)\). Call the resulting polynomial
\(P_g^0\), excluding only labels of \(g\). Write \(B_x=\sum b_a X_a\)
for the counts of omitted directions. Each omitted direction
contributes \(\min(p_i,p_j)\). Thus
\[
   \log P_f=\log P_g^0+B_x L_i+O_H(p_i),\qquad
   (\log P_g^0)'=-B_x T+O_H(M_2).
\]
These error bounds are uniform in the injection of the first
labels and in the multiplicities of the tied groups. The first
error has derivative \(O_H(p_i)\) too. Omitted labels
cost only \(O_H(p_i)\) and all higher differences are bounded by
a constant times \(\sum_j p_j\min(p_i,p_j)\le p_i\).
Using \(L'_i=L_i\),
\[
 (w_fP_f)'=w_g p_i^2 P_g^0
   \left(2+B_x(3L_i-T)+O_H(p_i+M_2+L_i^2+TL_i)\right).
\]
Summing over all \(g\) adds error \(O_H(M_2^2)\). Define
\[
 A_0=\sum_{x:d_x=2}\sum_g w_g[*]P_g^0,\qquad
 A_1=\sum_{x:d_x=2}\sum_g w_g[*](B_xP_g^0).
\]
Writing \(Z_k=\Ssum p_i^2L_i\), we obtain
\[
       0=(2A_0-4K)M_2+A_1(3Z_k-TM_2)+o(Z_k+TM_2).
\]
Indeed \(M_3\le Z_k/k\), since \(L_i\ge i p_i\).
First divide by \(M_2\) and use \(Z_k\le L_k M_2\) to obtain
\(A_0=2K>0\). This rules out the case in which all \(d_x\ge3\).

\hd{13. A record cut and the case of two core vertices}

If one positive contribution to \(A_0\) has \(B_x\ne0\), then
\(A_1>0\). Remove the source of the chosen variable \(X_a\)
from a positive full product in \(P_g^0\), and let \(B_x\) supply
it instead. Lemma 4 with weights \(p_i^2\), sequence \(L_i\) and
\(\nu=3/2\) applies because \(M_2\le p_k T\le L_k^2\).
Thus \(Z_k\ge3L_k M_2/5\ge3T M_2/5\) at arbitrarily late cuts.
The second term in the last display dominates the error, a
contradiction. This proves the third condition of Theorem 9.

For a single centre the only remaining case has no contacts
with the matching. In this case all minima are single masses.
Inclusion-exclusion for distinct labels expresses the objective
as a polynomial in the first \(h\) power sums and \(c\).
One can preserve those sums on a finite support. Indeed select
\(h\) distinct positive masses of an infinite optimizer. The
derivative matrix for their first \(h\) power sums has entries
\(j x_i^{j-1}\) and nonzero Vandermonde determinant up to \(h!\).
Truncate far enough out and use the inverse function theorem to
restore the missing moments by adjusting those \(h\) masses,
retaining positivity. Reorder if needed. This finishes Theorem 9.
\fmark

\subh{Theorem 10}
If there is an admissible \(R=\{x,y\}\) with \(B_R=2K_2\), then
finite attainment holds.

\emph{Proof.}
We may take \(d\ge3\), so \(|Z_R|\ge5\).
If \(x\) has just one neighbour \(z\) in \(Z_R\), the other
\(D=|Z_R|-1\) vertices there are private leaves of \(y\).
After deleting \(y\) and those leaves, the three edges \(xz\)
and \(2K_2\) give a perfect matching. Theorem 8 applies.

Suppose both degrees into \(Z_R\) are at least two.
Every optimal vector fixes both centres at zero. Indeed if
their values are \(u\ge v\), the loss on \(Z_R\) is at least
\(2u+(|Z_R|-2)v\), greater than \(u+v\) unless both vanish.
We can therefore use the matching polynomial of Section 11
with \(r=2\), retaining the true minimum factors on \(Z_R\).
Write \(w_{ij}\) for their product when \(x,y\) receive distinct
labels \(i,j\), respectively.

\hd{14. Two centres sharing their neighbours}

If both degrees are at least three, \(w_{ij}\le p_i^2p_j\) and
\(w_{ij}\le p_j^2p_i\). Reserve two neighbours for the squared
label and one for the other. For fixed \(j\),
\(w_{ij}/p_i^2\to0\) as \(i\to\infty\), so
\(\sum_{j\ne i}w_{ij}=o(p_i^2)\) by domination. Similarly in
the other direction. Tail terms and their derivatives are
\(o(M_2)\), which cannot cancel the head loss
\(-8M_2\sum_{i\ne j} w_{ij}+o(M_2)\).

We may assume that \(x\) has degree two. Write
\(v=|Z_R|-2\ge3\) for the number private to \(y\), and let
\(a_0\) of the other two be shared. Then
\[
                      w_{ij}=p_j^v p_i^{2-a_0}\min(p_i,p_j)^{a_0}.
\]
For \(i\ge k>j\) this is \(p_i^2p_j^v\). For \(j\ge k\) the total,
including derivatives, is \(O(M_3)\), which is \(o(Z_k)\) because
\(M_3\le Z_k/k\) as in Section 12.
The expansion and contradiction of Sections 12 and 13 therefore apply
unchanged to \(x\), with \(K=2\sum_{i\ne j}w_{ij}\).
Thus \(x\) touches neither matching edge and
\[
                     \sum_j p_j^v G_j=4\sum_{i\ne j}w_{ij}.   \tag{4}
\]
Here \(G_j\) is the two-edge coefficient when only label \(j\)
is excluded, and only restrictions from \(y\) are imposed.

Write \(H_{aj}=2c+\sum_{l\ne j}h_{al}\) for the two individual
edge totals in this problem, and \(H_j=H_{1j}+H_{2j}>0\).
Then \(G_j=H_{1j}H_{2j}-\sum_{l\ne j}h_{1l}h_{2l}\).
At \(j<k\le i\), excluding label \(i\) as well changes \(G_j\)
to \(G_j-2p_iH_j+8p_i^2\), since both weights there are \(2p_i\).
For \(j<k\) one has \(H'_{aj}=0,\ G'_j=-8M_2\).
Differentiating all terms with \(j<k\), including those with \(i<k\),
gives
\[
 \sum_{j<k}\left[-8M_2\sum_{i\ne j}w_{ij}
         +p_j^v(2M_2G_j-6M_3H_j+32M_4)\right].
\]
Extending the sum to every \(j\) costs \(O(M_2 M_3)\).
By (4) the derivative of this part is
\(-6M_3\sum_j p_j^v H_j+O(M_2 M_3+M_4)\).

\hd{15. Resolving a cubic cancellation}

For \(v>3\), all terms with \(j\ge k\) together have derivative
\(O(M_v)=o(M_3)\). If \(a_0>0\), even at \(v=3\) we have
\(\sum_{i\ne j} w_{ij}=o(p_j^v)\) because the minimum factor
vanishes at fixed \(i\) and the normalized weights are dominated
by \(p_i^2\). Neither case can cancel the negative cubic term.

It remains that \(v=3,\ a_0=0\).
Now \(w_{ij}=p_i^2p_j^3\). If \(y\) touches neither matching edge
use the moment argument of Section 13. Otherwise use the expansion
of Section 12 with \(y\) the sole tail centre.
For a fixed label \(i\) of \(x\), let \(P_i^0\) omit directions
touching \(y\) and let \(B_y\) count those directions. Set
\[
 C_0=\sum_i p_i^2[*]P_i^0,\quad
 C_1=\sum_i p_i^2[*](B_y P_i^0),\quad
 Z=\Ssum p_i^3 L_i .
\]
For \(j\ge k>i\) one has
\[
 P_f=P_i^0(1+B_y L_j+O_H(p_j+L_j^2)),\qquad
 (\log P_i^0)'=-B_y T+O_H(M_2).
\]
The summand now has derivative \(3p_j^3\) from the moving power. The terms with \(j\ge k\) give in total
\[
                  3C_0 M_3+C_1(4Z-TM_3)+o(Z+TM_3).
\]
Contributions with both labels in the tail and extensions of the
coefficient sums cost \(O_H(M_2 M_3)\). This and the head error
are negligible since \(M_2\le p_k T,\ M_4\le Z/k\) and \(L_k\to0\).

Divide the total derivative by \(M_3\) and take the limit.
We must have \(3C_0=6\sum_j p_j^3 H_j>0\).
As \(y\) touches the matching, Section 13 gives \(C_1>0\).
Use Lemma 4 with \(p_i^3,L_i,\nu=2\). The hypothesis follows
from \(M_3\le L_k^3\).
At the resulting cuts \(Z\ge2L_k M_3/3\ge2TM_3/3\).
The positive \(C_1\) term now dominates the error. The total
derivative cannot vanish. This proves Theorem 10. \fmark

\hd{16. Coverage and remaining cases}

\subh{Completion of Theorem A}
Theorems 6 and 8 with Section 10 cover \(d\le2\), including
the balanced case. Theorem 5 applies unless some admissible \(R\)
leaves exactly two independent edges. In that event
\[
                            h=2|R|+d+4 .
\]
When \(d\ge3\), such an \(R\) cannot be empty. If it has one
vertex, Theorem 9 applies to that centre. If it has two, use
Theorem 10. For \(h\le12\) these exhaust the possibilities. \fmark

A counterexample would therefore have \(h\ge13,\ d\ge3\), and
an admissible remainder of two independent edges with at least
three core vertices. In addition, Section 7 requires a full set
for which assignment to one or two factors per vertex fails.
These are necessary conditions. We have no counterexample.

\subh{Independent finite checks}
The Python programs use only standard libraries. Run
\code{python3 -B anc/finite\_core.py} to reproduce the following
classification on graphs without isolated vertices. The generation
adds a vertex of minimum degree, refines vertex colours by
neighbourhood counts, and canonicalizes the remaining permutations.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{lrrrrrrr}
\toprule
Order & 2 & 3 & 4 & 5 & 6 & 7 & 8\\
\midrule
Classes & 1 & 2 & 7 & 23 & 122 & 888 & 11,302\\
Balanced & 1 & 1 & 6 & 13 & 102 & 642 & 10,432\\
\bottomrule
\end{tabular}
\end{center}
The script \code{anc/core\_check.py} compares the two-centre
formula and its directional derivative to direct assignments
on 81,400 cases. It also checks 144 exact head identities.
These computations test intermediate formulas only.

\subh{Sources and verification boundary}
The variational formula and the question are from \cite{K},
building on \cite{A1,A2,FK}.
Specified pattern probabilities have a separate literature
\cite{O}. The profile bound here is a sufficient quantitative
estimate. We have not established priority. The Lean certificate
\code{anc/Profile.lean} checks the finite arithmetic of
Sections 8 and 9. Theorems A and 5--10 are not Lean declarations.

\par\medskip
\noindent\textit{Research methods.}
OpenAI Codex assisted with the mathematical arguments, checks,
and preparation of the manuscript; the author assumes responsibility
for the content.
\par\medskip
\linespread{1.08}\selectfont

\end{document}